\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Minimum hulls for $k=6h+5$]{Minimum hulls of regular polygon animals\\ with $6h+5$ sides}
\newcommand{\area}{\operatorname{area}}
\begin{abstract}
We determine the first correction to the triangular packing
term for the least hull area of a whole-side connected system
of $n$ regular $k$-gons, as $k$ tends to infinity through
integers congruent to five modulo six. At apothem one half
the answer is $\sqrt3\,n/2+\pi n/(6k)+O(\sqrt n+n/k^2)$.
The upper bound holds for a path with no extra contacts.
The proof of the lower bound uses the angular gaps between
consecutive edges of a spanning tree. A local compensation
at the end of a gap permits the same estimate at a branch
point as on a path.
\end{abstract}
\maketitle
\section{Introduction}
Let $H_k(n)$ be the minimum area of the convex hull of $n$
regular $k$-gons of apothem $1/2$, with disjoint interiors
and connected through whole sides. Let $H_k^p(n)$ be the
corresponding minimum for paths, where nonconsecutive cells
are disjoint even on the boundary. See the authors of the enumeration study \cite{KK}
for polygon animals and \cite[II.10 and II.11(6)]{K}
for the minimum problem. Put $D=\sqrt3/2$ and $t=\pi/k$.

\begin{theorem}\label{main}
For $k=6h+5$ tending to infinity, uniformly for $n\ge1$,
there is an absolute constant $C$ such that
\[
 n(D+t/6)-C(1+nt^2)\le H_k(n)\le H_k^p(n)
                  \le n(D+t/6)+C(\sqrt n+nt^2).
\]
In particular, if also $n/k^2\to\infty$, then
\[
        k(H_k(n)/n-D)\longrightarrow \pi/6
\]
and the same limit holds for paths.
\end{theorem}

We previously obtained the order of the excess above $Dn$
for all odd $k$ in \cite{O}, and the second-order coefficient
for odd multiples of three in \cite{S}. Here the first-order
term comes from the angle grid itself. At a centre with six
near neighbours a whole-side contact fixes the orientation
of the cell. A second contact cannot be at an exact multiple
of $60^\circ$ from the first. We measure how much the surrounding
distances must increase, taking care that an increase in one
distance can compensate for several angular errors.
The argument depends on the residue of $k$ and leaves the
coefficient for $k=6h+1$ undetermined.

\section{Local distances and area}
We recall the estimates from \cite[Lemma 2]{S}. They use
only unit separation and the presence of a unit neighbour
at every centre, so apply to the present residue as well.
Assume $n\ge2$. Cut the Voronoi cell of a centre $z$ by
the disk of radius $1/\sqrt3$ about $z$. Write $D+\delta_z$
for its area. Then $\delta_z\ge0$. The portion inside the
convex hull of the polygons has area at least
$D+\min(\delta_z,c_0)$ except at a bounded number of centres,
where $c_0>0$ is absolute. When $\delta_z$ is small there
are six neighbours at distances $1+O(\delta_z)$ with
successive angles $\pi/3+O(\delta_z)$, including all unit
neighbours, and
\begin{equation}\label{area}
 \delta_z\ge\frac1{2\sqrt3}\sum_{i=1}^6(l_i-1)-O(\delta_z^2),
\end{equation}
where $l_i$ are the six distances.

For context, a neighbour at distance $l<2/\sqrt3$ removes
a circular cap with half-angle $a=\arccos(\sqrt3\,l/2)$.
The caps are disjoint in their interiors by unit separation.
Their areas are $(a-\sin a\cos a)/3$, a strictly convex
function up to $a=\pi/6$. Comparing with the chord from
zero to $\pi/6$ gives the six directions in the small-deficit
case, and differentiation at $l=1$ gives \eqref{area}.
The boundary estimate in \cite{S} uses the hull of the
inscribed disks. A supporting line cutting the truncated
cell requires an angular gap in the neighbour caps. The
unused gap compensates for the cut except possibly near
a bounded number of corners.

Fix $K=40$. Call $z$ good when $\delta_z\le Kt$, and
write $b$ for the number of other centres. Call $z$ interior
for this proof if every centre within distance two of $z$,
including $z$ itself, is good. There are at most $25b$
noninterior centres by packing disks of radius $1/2$.
Let $\mathcal E$ consist of pairs of good centres at distance
less than $2/\sqrt3$. For small $t$ these are mutual neighbours
in their six-point lists, since a seventh centre within
that distance is excluded by the cosine law between two
successive directions. Give each edge $e$ of $\mathcal E$
the weight
\[
 s_e=\frac{\sqrt3}{t}(l_e-1),\qquad S=\sum_{e\in\mathcal E}s_e.
\]
The weights are nonnegative and bounded by an absolute
constant. Summing \eqref{area} and the boundary estimates
gives for the area $H$ of the hull
\begin{equation}\label{sumarea}
           H\ge Dn+tS/3+Ktb-O(1+nt^2).
\end{equation}
In particular no perimeter error is needed.

\section{A sector inequality}
Choose a spanning tree of whole-side contacts. At each
interior centre $Z$ the six neighbours in circular order
give a fan of six triangles. Each side of these triangles
belongs to $\mathcal E$, since successive neighbours have
distance $1+O(t)$. Divide the fan into sectors between
consecutive tree edges. At a leaf take a single sector of
six triangles, starting and ending at its tree edge.
For a sector let $m$ be its number of triangles, $W$ the
sum of the weights of their outer edges opposite $Z$, and
$I$ the sum on the internal rays from $Z$. Its bounding
tree edges have zero weight.

If the angle of the sector is $2at$, put $j=a-m(h+1)$.
Here $a$ is an integer, since the bounding contacts occur
at side normals of the central polygon. The cosine law in
a triangle with radial weights $u,v$ and outer weight $w$
gives an angle
\[
            \pi/3+(2w-u-v)t/3+O(t^2)
\]
at $Z$. The error is uniform since the weights are bounded.
Adding, and using $k=6h+5$, gives
\begin{equation}\label{angle}
 W-I=\frac{3}{2t}(2at-m\pi/3)+O(t)
                  =m/2+3j+O(t).
\end{equation}
Associate to this sector the number $1+j$. The sum of
these numbers at a vertex of tree degree $d$ equals
\begin{equation}\label{target}
              d+k-6(h+1)=d-1.
\end{equation}
This identity also applies at a leaf.

Call a sector active if $j\ge0$. An inactive one has
$1+j\le0$. For an active sector with $m\ge2$ we have
\begin{equation}\label{room}
 W\ge 1+j+\tfrac12(m-2)+I-O(t).
\end{equation}
Thus besides its assigned number the sum covers $1/2$
for each triangle except the two end triangles, and all
the weights on internal rays.

When $m=1$, the unique outer weight is
$1/2+3j+O(t)$, so $j\ge0$ for small $t$. For $j\ge1$
the weight covers $1+j$ on its own. Call the remaining
case $m=1,j=0$ a \emph{short sector}. Its outer edge
has weight $1/2+O(t)$ and the assigned number is one.
We next show how to make up this difference.

\begin{lemma}\label{compensation}
For all sufficiently large $k=6h+5$,
\[
              2S\ge n-2-200b-O(nt).
\]
\end{lemma}
\begin{proof}
Let $W_*$ be the sum of $W$ over the active sectors of
interior centres. Each outer edge occurs at most once on
each side. Indeed for a base of length $1+O(t)$ the third
vertex is within $O(t)$ of one of the two equilateral
positions, and two centres cannot occupy one such region.
Thus $2S$ allows two copies of each weight. Write $N$ for
the number of short sectors. An outer edge of a short
sector cannot be opposite another one-triangle sector,
as four tree edges would then make a cycle. In particular
the $N$ corresponding edges are distinct.

If the opposite copy of a short sector's edge is unused
in $W_*$, it supplies $1/2+O(t)$ from $2S-W_*$. If used,
it belongs to an active sector of at least two triangles.
For an occurrence away from its ends, the term $(m-2)/2$
in \eqref{room} provides $1/2$, once per such triangle.
It remains to consider the end triangles.

\begin{figure}
\centering
\begin{tikzpicture}[scale=2.25]
\coordinate (A) at (0,0);
\coordinate (B) at (1,0);
\coordinate (C) at (.5,.866);
\coordinate (F) at (.5,-.866);
\coordinate (E) at (1.5,-.866);
\draw[very thick,blue!65!black] (B)--(C)--(A)--(F)--(E);
\draw[dashed] (F)--(B)--(E);
\draw[red!75!black,thick] (A)--(B);
\foreach \p/\where in {A/left,B/right,C/above,F/below,E/right}{
 \fill (\p) circle (.022);
 \node[\where] at (\p) {$\p$};}
\end{tikzpicture}
\caption{The edge $AB$ of the short sector at $C$ occurs
at an end of a sector at $F$. The tree edges $AC,AF$
force a two-triangle sector at $A$ with internal ray $AB$.
The continuation $FE$ illustrates one possible sector at $F$.}
\end{figure}

Write $AB$ for the edge, $C$ for the short sector centre
and $F$ for the opposite centre. Suppose $AF$ is the
bounding tree edge at this end. We have tree edges $AC,BC,AF$.
The edge $AB$ is not in the tree. At $A$ the two rays
$AC,AF$ enclose exactly two triangles on the side containing
$AB$, as is seen from the two near-equilateral triangles
on opposite sides. In particular, if $A$ is interior they
bound a sector with $m=2$ and $I=s_{AB}=1/2+O(t)$.
This sector must be active: otherwise \eqref{angle} gives
$W\le I-2+O(t)<0$. Thus the term $I$ in \eqref{room}
supplies the missing half up to $O(t)$. No such term is
used twice because the edge $AB$ identifies the short
sector uniquely and the two-triangle sector has only one
internal ray.

If $A$ is noninterior we allow a loss of $1/2$. There are
at most $6\cdot25b$ such occurrences since $A$ is good,
the edges are distinct and each good centre has at most
six incident edges of $\mathcal E$.

Explicitly, let $R_*$ be the sum of $(m-2)/2+I$ over
active sectors with $m\ge2$. What we have shown is
\[
 \tfrac12 N\le(2S-W_*)+R_*+75b+O(nt).
\]
On the other hand \eqref{room} and the single-triangle
estimates give
\[
 \sum_{Z\ {\rm interior}}(d_Z-1)+R_*
                        \le W_*+\tfrac12 N+O(nt).
\]
Combining, the tree degree sum gives $n-2$ before
discarding noninterior centres. At most $5\cdot25b$ is
lost in that step by the degree bound six. This proves
the lemma.
\end{proof}

Substitution in \eqref{sumarea} proves the lower bound of
Theorem~\ref{main}, since $40>200/6$. The case $n=1$
is covered by the absolute constant.

\section{A connection with prescribed first variation}
Put $\alpha=\pi/6-t/3=(h+1/2)t$, $c=\cos\alpha$ and
$s=\sin\alpha$. Choose type $A$ with outward normals
$-\alpha+2t\mathbb Z$, and type $B$ with the opposite
normals. A step is a unit displacement at an outward normal
of the current cell, with the next cell of the other type.
Two steps at $-\alpha,\alpha$ from type $A$ give
displacement $(2c,0)$. We will connect rows of such pairs
at a relative height $1+O(t^2)$.

\begin{lemma}\label{walk}
There is a walk of $38$ steps from type $A$ to type $A$
with displacement $V=(28c+x,y)$ such that
\[
 |x|\le 400000t^2,\qquad
           1+600000t^2\le y\le1+1400000t^2.
\]
Its central thirty steps approach angles $-\pi/6$ for
indices $0$ through $12$ except $3,9$, which approach
$-\pi/2$, and $\pi/6$ for indices $13$ through $29$.
The four initial and four final steps lie within $30^\circ$
of downward and upward vertical, respectively.
\end{lemma}
\begin{proof}
Round the thirty central angles to the nearest available
directions for their positions. Their sum as vectors is
$V_0$ within $30t$ of $(28D,1)$. Let
\[
        W=((28c,1+10^6t^2)-V_0)/t .
\]
Then $|W|\le41$ for small $t$. Take unit vectors $u_1,u_2$
at angles $20^\circ$ on either side of the upward vertical.
Write $W=\lambda_1u_1+\lambda_2u_2$. Each coefficient has
modulus at most $41/\sin40^\circ<65$.

Let $R_\theta$ denote rotation by $\theta$. For each $i$
choose $\delta_i$ of modulus less than $5^\circ$ with
$-800\sin\delta_i=\lambda_i$. Plan the four upward steps
in two pairs, rounding $R_{\delta_i}u_i,R_{-\delta_i}u_i$
to available directions. For the four downward steps use
the negatives of this list in reverse order. The reversed
positions have opposite parity, so this is legal. Now rotate
the first upward step of each pair by $400t$ and the second
by $-400t$, preserving the direction grid.

Indeed with $J$ rotation by $\pi/2$,
\[
    400J(R_{\delta_i}u_i-R_{-\delta_i}u_i)=\lambda_i u_i .
\]
Thus the eight added steps contribute $tW$ to first order.
In each rotated step the rounding contributes error at most
$400t^2$ to the linear term. The remainder is at most
$(400t)^2/2$ by Taylor's formula. The total error is below
$400000t^2$. This proves the claimed bounds. Large absolute
constants here simplify rounding and have no effect on
the coefficient.
\end{proof}

\section{Joining the rows}
We describe the arrangement to check that the connection
lemma suffices even for the path restriction. The layout
uses alternating ends as in \cite{O,S}. Set
\[
  M=\lceil\sqrt n\rceil,\qquad
  L=\max(5000,\lceil n/(2M)\rceil),\qquad P_j=jV
                         \quad(0\le j<M).
\]
In row $j$ take the centres of types $A,B$ in pairs
\[
              P_j+(-2ic,0),\qquad P_j+(-(2i+1)c,-s)
                         \quad(0\le i\le L).
\]
For $j$ even with $j+1<M$ attach identical links of forty
steps at $P_j,P_{j+1}$. Their first step is at $-\alpha$
and the remaining steps are nearest the downward vertical,
breaking ties identically. The two final centres have type
$A$ and differ by $V$. Join them by Lemma~\ref{walk}.
For odd $j$ connect the left ends after a half-turn.

We verify that all unintended distances exceed $\sec t$,
twice the circumradius. Extend each row to include the first
step of its right link when present. Within a row two or
more steps give horizontal separation at least $2c$. Rows
at least two apart have vertical separation at least $2y-s$.
For adjacent rows like types have vertical separation $y$
and unlike types have squared distance at least
\[
 (c-|x|)^2+(y-s)^2
       =1+y(y-2s)-2c|x|+x^2
       =1+(2D/3)t+O(t^2)>\sec^2 t .
\]
Here $2s=1-(2D/3)t+O(t^2)$, which is the reason for the
choice of residue.

The remaining comparisons have strict margins in the limit.
Relative to $P_j$, the extended end tends to $(D,-1/2)$
and the vertical portion continues to $(D,-39.5)$.
From its second step onward it is horizontally separated
from all earlier rows by at least $28D$ in the limit and
vertically separated from later rows by at least two.
The second step ends at distance $\sqrt3$ from $P_j$,
and the remaining points are farther from the original row.

The initial and final groups of four steps below the links
stay within two horizontal units of their respective vertical
lines and advance at least $D$ vertically per step. Their
strips are disjoint. In the central walk the first thirteen
steps descend by at least $1/2$ each in the limit. Thus all
points after the first step in this descending part lie at
least $D+1/2$ below the points strictly above the starting
point in the preceding group. The ascending part satisfies
the reversed comparison at the other end. Horizontally the
ascending part is separated from the initial group by at
least $11D-2$, and the descending part from the final group
by at least $17D-2$. Within the central walk two successive
steps either advance $2D$ horizontally or have resultant
length $\sqrt3$ when one is vertical. Every three advance
at least $2D$ horizontally and the horizontal coordinate
is nondecreasing in the limit.

Different right connections start at least two indices
apart. Their horizontal projections stay within four units
of the intervals between their row ends. Thus they have
a horizontal gap of at least $28D-8$ in the limit. The
walks below the links stay far below their own and subsequent
rows and to the right of earlier rows. All these comparisons
are uniform: the horizontal increment between rows stays
above $23$, the vertical increment above one, each connection
has bounded size and the four-step groups satisfy the same
bounds for every choice of rounding. No convergence of their
individual angles is required.

For the left ends put $U=(-(2L+1)c,-s)$. The half-turn
$z\mapsto(M-1)V+U-z$ exchanges types and reverses the
order of the unextended rows. Apply this to the right
connections for the reversed pairs of indices. The preceding
checks use only separation of the initial indices by at
least two. The connecting paths lie within $78$ of their
respective lines of row ends, and these lines have distance
\[
       |\det(V,U)|/|V|\ge ((2L+1)0.8-26)/26>160
\]
for small $t$. This excludes all remaining contacts.

The result is a path. Its cells lie within bounded distance
of the parallelogram spanned by $(-2Lc,0)$ and $(M-1)V$,
which has perimeter $O(\sqrt n)$ and area
\[
       2Lc(M-1)y\le n(D+t/6)+O(\sqrt n+nt^2),
\]
since $c=D+t/6+O(t^2)$. Enlargement by a disk of fixed
radius costs $O(\sqrt n)$. Truncate the path to $n$ cells
to obtain the upper bound, completing Theorem~\ref{main}.

\medskip
The accompanying Lean file \texttt{Item21Fifth.lean}
verifies the residue calculation, the sum at a vertex, the
sector inequalities, the endpoint implication and the
aggregation and area estimates under their stated hypotheses.
The geometric compensation argument, analytic estimates and
construction remain written proofs.

\end{document}